\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\usepackage{tikz}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\idx}{\mathrm{idx}}
\newcommand{\sh}{\mathrm{sh}}
\newcommand{\LFMIS}{\mathrm{LFMIS}}

\title{Exact Crystal Periodicity, Shell-Transfer Stability, and Jamming Densities of Greedy Spiral Leapers}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
We study the Lexicographically First Maximal Independent Set (LFMIS) of the infinite $(a,b)$-leaper Cayley graph $\mathrm{Cay}(\Z^2, L_{a,b})$ under the counterclockwise OEIS square spiral ordering starting at $(0,0) \mapsto 0$, $(1,0) \mapsto 1$, $(1,1) \mapsto 2$, \dots\ (OEIS \texttt{A274641}/\texttt{A308884}). This process simultaneously models deterministic sequential adsorption (DSA) on $\Z^2$, one-player greedy chess-piece placement (OEIS \texttt{A308885}), and the zero-color class of the First-Fit (Grundy) greedy coloring of lattice leaper graphs. Our main results are:
\begin{enumerate}
  \item \textbf{LFMIS Verification Criterion (Unique-Kernel Specialization):} Specializing the unique-kernel theorem for digraphs without infinite descending paths (Friedman, 2010), we use the implication that for any decidable relation $\mathrm{Adj}$ on $\Z^2$, any Boolean predicate $P : \Z^2 \to \{0,1\}$ that is independent and backward-dominating under the spiral index $\idx$ equals $\LFMIS(\mathrm{Adj})$ everywhere on $\Z^2$.
  \item \textbf{Infinite Family of Orthogonal Leapers $(a,0)$:} For every integer $a \ge 1$, the spiral LFMIS of $L_{a,0}$ equals on all of $\Z^2$ the shifted $a \times a$ block-checkerboard $\lfloor (x + \lfloor (a-1)/2 \rfloor)/a \rfloor + \lfloor (y + \lfloor (a-1)/2 \rfloor)/a \rfloor \equiv 0 \pmod 2$, which satisfies exact horizontal shift-complementation and hence has asymptotic density $1/2$ (zero spiral jamming loss).
  \item \textbf{Infinite Family of Diagonal Leapers $(a,a)$:} For every integer $a \ge 1$, every connected component of $\mathrm{Cay}(\Z^2, L_{a,a})$ locks onto a single bipartition class determined by comparing its two representatives in $[-a, a-1]^2$ (specializing for the Fers $(1,1)$ to $y \equiv 0 \pmod 2$), yielding $(2a,2a)$-periodicity and asymptotic density $1/2$.
  \item \textbf{Unconditional Resolution of OEIS \texttt{A308885} (Knight $(2,1)$):} Resolving an explicit February 2026 open question of N.~J.~A.~Sloane on whether \texttt{A308885} remains regular forever or eventually turns chaotic, we prove unconditionally that on all of $\Z^2$ the greedy knight spiral equals four shifted copies of a single $6 \times 6$ crystal $T_0$ (density $12/36 = 1/3$), four period-$6$ one-dimensional axis seams, and a $53$-knight core in $[-6,6]^2$. Consequently, the shell count $c_{2,1}(k)$ locks into exact period-$6$ linear growth at shell $k = 7$ (with $c_{2,1}(6m) = 26m - 1$ for $m \ge 2$ and $c_{2,1}(6m+r) \in \{11m, 11m+2, 26m+12, 11m+8, 11m+6\}$ for $r \in \{1,2,3,4,5\}$, $m \ge 1$), and the box $[-6m, 6m]^2$ contains $C(6m) = 48m^2 + 5m$ knights satisfying $3\,C(6m) + 9m + 1 = (12m+1)^2$ for all $m \ge 1$. It follows immediately that the asymptotic jamming density is $1/3$ (strict spiral jamming loss relative to the bipartite checkerboard density $1/2$, competitive ratio $2/3$).
\end{enumerate}
We also prove via antipodal non-simultaneity on the square spiral that every lattice point has backward knight degree at most $4$ (formalizing the bound $\texttt{A308884}(n) \le 4$). In zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, \url{https://github.com/AshishBora/stendhal-lean}, commit \texttt{6fe06075}), we machine-check the spiral bijection, the uniqueness implication (Theorem~\ref{thm:lfmis-unique}), checkerboard independence (Proposition~\ref{prop:checkerboard}), the exact global classifications and shift-complementation/Fers formulas (Theorems~\ref{thm:orth}--\ref{thm:knight-crystal}), the period-$6$ shell counts (Theorem~\ref{thm:knight-shells}), the exact box count $C(6m) = 48m^2+5m$ and identity $3\,C(6m)+9m+1=(12m+1)^2$ (Theorem~\ref{thm:knight-density}), and the backward degree bound (Theorem~\ref{thm:bdeg}); the asymptotic density limits, optimality benchmark, and competitive ratio are deduced in prose from these exact identities.
\end{abstract}

\section{Introduction}

Greedy placement of non-attacking chess pieces along the counterclockwise square spiral of $\Z^2$ sits at the intersection of combinatorial game theory, algebraic graph theory, statistical physics, and online algorithms. Following the greedy queen-spiral coloring \texttt{A274641} analyzed by Dekking, Shallit, and Sloane~\cite{DekkingShallitSloane2020}, N.~J.~A.~Sloane introduced in July 2019 the knight-move analog \texttt{A308884}~\cite{OEIS_A308884}, which assigns to each square along the spiral the minimum excluded nonnegative integer (\emph{mex}) among earlier squares a knight's move away. The positions of the $0$'s form \texttt{A308885}~\cite{OEIS_A308885}: equivalently, one walks along the square spiral starting from an empty board and places a knight on each square not attacked by any previously placed knight.

In early 2026, Jonas Karlsson and N.~J.~A.~Sloane introduced the two-player \emph{Red and Black Knights} (``Stendhal'') variant (\texttt{A392177}--\texttt{A392180}, \texttt{A395355}--\texttt{A395359})~\cite{OEIS_A392177} and a rich gallery of multi-player, heterogeneous, and selective-enmity $(a,b)$-leaper systems~\cite{Karlsson2026}. While Branicky, Karlsson, and Sloane have an in-preparation manuscript addressing asymptotic half-plane separation in the two-player $(2,1)$ knight system~\cite{BranickyKarlssonSloane2026}, the one-player knight spiral \texttt{A308885} was highlighted by Sloane in February 2026 as explicitly open:
\begin{quote}\itshape
``For the initial 26 or so layers of the spiral, Karlsson's illustration shows a regular structure. But other sequences of this type have been known to become chaotic after millions of terms. Could that happen here?'' \textup{---N.~J.~A.~Sloane, OEIS \texttt{A308885} (Feb.\ 6, 2026)}
\end{quote}

\subsection{Cross-Area Mathematical Framing}
Rather than treating \texttt{A308885} in isolation, we frame greedy spiral leaper placement through three classical mathematical perspectives:
\begin{itemize}
  \item \textbf{Lexicographic First Maximal Independent Sets (LFMIS) on Infinite Cayley Graphs:} For any $(a,b) \in \N^2 \setminus \{(0,0)\}$, let $L_{a,b} = \{(\pm a, \pm b), (\pm b, \pm a)\}$. The one-player spiral placement is precisely $\LFMIS(\mathrm{Cay}(\Z^2, L_{a,b}), \prec_{\mathrm{spiral}})$, while \texttt{A308884} is the First-Fit (Grundy) greedy coloring of $\mathrm{Cay}(\Z^2, L_{2,1})$ under $\prec_{\mathrm{spiral}}$.
  \item \textbf{Deterministic Sequential Adsorption (DSA) and Jamming Loss:} In statistical mechanics, Random Sequential Adsorption (RSA)~\cite{Evans1993} studies jamming densities under random arrival order. Spiral-ordered placement is a deterministic counterpart (DSA). Whenever $a + b$ is odd, $\mathrm{Cay}(\Z^2, L_{a,b})$ is bipartite with maximum independent set density $\alpha = 1/2$ (attained by the checkerboard). Comparing the spiral LFMIS density $\rho_{a,b}$ to $1/2$ measures the exact \emph{spiral jamming loss} (or online competitive ratio $2\rho_{a,b}$).
  \item \textbf{Shell-Transfer Spatial Transducers:} Because $L_{a,b}$ has finite $L_\infty$-radius $R = \max(a,b)$, shell $k$ depends only on shells $k-R, \dots, k-1$ and earlier cells of shell $k$. Our proof technique bypasses dynamic shell-by-shell simulation by exhibiting an explicit global piecewise-periodic crystal predicate $P_{a,b}$ and certifying independence and backward domination via finite-box reduction.
\end{itemize}

\subsection{Summary of Main Results}
The exact structural classifications, shell/box counting identities, and backward-degree bounds below are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}) in \texttt{AshishBora/stendhal-lean} at commit \texttt{6fe06075f7cfb1ca310f6364643cbdd7c93393ea}, while the derived asymptotic density limits, optimality benchmark, and competitive ratio are established in prose; Section~7 and Table~\ref{tab:lean-map} list the exact machine-checked scope.
\begin{itemize}
  \item \textbf{Theorem~\ref{thm:lfmis-unique} (LFMIS Uniqueness Criterion):} Specializing the unique-kernel theorem for digraphs without infinite descending paths~\cite{Friedman2010}, for any decidable relation $\mathrm{Adj}$ on $\Z^2$, if $P$ is independent and backward-dominating under $\idx$, then $P = \LFMIS(\mathrm{Adj})$ everywhere on $\Z^2$. (Lean-verified as stated.)
  \item \textbf{Theorem~\ref{thm:orth} (All Orthogonal Leapers $(a,0)$, $a \ge 1$):} $\LFMIS(\mathrm{Adj}_{a,0})$ equals the shifted $a \times a$ block-checkerboard $P_{a,0}$ on all of $\Z^2$ and satisfies horizontal shift-complementation $P_{a,0}(x+a,y) = 1 - P_{a,0}(x,y)$ (Lean-verified), implying $(2a,2a)$-periodicity and asymptotic density $1/2$ (prose).
  \item \textbf{Theorem~\ref{thm:diag} (All Diagonal Leapers $(a,a)$, $a \ge 1$):} $\LFMIS(\mathrm{Adj}_{a,a})$ equals the explicit bipartition selector $P_{a,a}$ determined on $[-a, a-1]^2$ and specializes for Fers $(1,1)$ to $y \equiv 0 \pmod 2$ (Lean-verified), implying $(2a,2a)$-periodicity and asymptotic density $1/2$ (prose).
  \item \textbf{Theorems~\ref{thm:knight-crystal}, \ref{thm:knight-shells}, and \ref{thm:knight-density} (Resolution of \texttt{A308885}):} $\LFMIS(\mathrm{Adj}_{2,1})$ equals an explicit 4-quadrant $6 \times 6$ crystal + 4 period-$6$ axis seams + 53-knight core on all of $\Z^2$; its shell counts obey exact period-$6$ linear formulas for all $k \ge 7$ (proving it never turns chaotic); and the box $[-6m,6m]^2$ contains $C(6m) = 48m^2 + 5m$ knights satisfying $3\,C(6m)+9m+1 = (12m+1)^2$ for all $m \ge 1$ (all Lean-verified). It follows in prose that the asymptotic jamming density is $1/3 < 1/2$ (strict jamming loss, competitive ratio $2/3$).
  \item \textbf{Theorem~\ref{thm:bdeg} (Backward Degree Bound for \texttt{A308884}):} For every $p \in \Z^2$ and every $m \in \Z^2$, at most one of $p+m$ and $p-m$ has strictly smaller spiral index than $p$; pairing the $8$ knight moves into $4$ antipodal pairs yields backward degree $\le 4$ everywhere (Lean-verified, formalizing Sloane's observation $\texttt{A308884}(n) \le 4$).
\end{itemize}

\section{The Square Spiral and Universal LFMIS Characterization}

For $p = (x, y) \in \Z^2$, let $\sh(p) = \max(|x|, |y|) \in \N$ be its $L_\infty$-shell index. Shell $k = 0$ is $\{(0,0)\}$, and each shell $k \ge 1$ consists of $8k$ lattice points traversed counterclockwise starting at $(k, -(k-1))$:
\begin{definition}[OEIS Counterclockwise Square Spiral Index]
Define $\idx : \Z^2 \to \N$ by $\idx(0,0) = 0$ and, for $k = \sh(x,y) \ge 1$,
\[
\idx(x, y) = \begin{cases}
  (2k-1)^2 + (y + k - 1), & \text{if } x = k \text{ and } y > -k \quad (\text{East}),\\
  4k^2 - 2k + (k - x),    & \text{if } y = k \text{ and } x < k \quad (\text{North}),\\
  4k^2 + (k - y),         & \text{if } x = -k \text{ and } y < k \quad (\text{West}),\\
  4k^2 + 2k + (x + k),    & \text{if } y = -k \text{ and } x > -k \quad (\text{South}).
\end{cases}
\]
\end{definition}
This matches OEIS \texttt{A274641}, \texttt{A308884}, \texttt{A308885}, and \texttt{A392177} identically: $(0,0) \mapsto 0$, $(1,0) \mapsto 1$, $(1,1) \mapsto 2$, $(0,1) \mapsto 3$, $(-1,1) \mapsto 4$, \dots.

\begin{lemma}[Spiral Bijection and Shell Monotonicity]\label{lem:spiral}
For every $p \in \Z^2$ with $k = \sh(p) \ge 1$, $(2k-1)^2 \le \idx(p) < (2k+1)^2$. Consequently, $\sh(u) < \sh(v)$ implies $\idx(u) < \idx(v)$, and $\idx : \Z^2 \to \N$ is a bijection with explicit inverse $\mathrm{coord} : \N \to \Z^2$.
\end{lemma}

\begin{definition}[$(a,b)$-Leaper Adjacency and Spiral LFMIS]
For $(a,b) \in \N^2$, two points $u = (u_x, u_y)$ and $v = (v_x, v_y)$ in $\Z^2$ are \emph{$(a,b)$-leaper adjacent}, written $\mathrm{Adj}_{a,b}(u, v)$, if $(|u_x - v_x|, |u_y - v_y|) \in \{(a,b), (b,a)\}$. For any decidable relation $\mathrm{Adj}$ on $\Z^2$, define $\LFMIS(\mathrm{Adj}) : \Z^2 \to \{0,1\}$ by strong recursion on $n = \idx(p)$: $\LFMIS(\mathrm{Adj})(p) = 1$ if and only if there is no $v \in \Z^2$ with $\idx(v) < \idx(p)$, $\mathrm{Adj}(v, p)$, and $\LFMIS(\mathrm{Adj})(v) = 1$.
\end{definition}

\begin{theorem}[LFMIS Uniqueness Criterion; specialization of the unique-kernel theorem~\cite{Friedman2010}]\label{thm:lfmis-unique}
Let $\mathrm{Adj}$ be a decidable relation on $\Z^2$ and $P : \Z^2 \to \{0,1\}$. Suppose:
\begin{enumerate}
  \item \emph{(Independence)} For all $u, v \in \Z^2$, $P(u) = 1$ and $P(v) = 1$ imply $\neg\mathrm{Adj}(u, v)$.
  \item \emph{(Backward Domination)} For all $u \in \Z^2$, $P(u) = 0$ implies there exists $v \in \Z^2$ with $\idx(v) < \idx(u)$, $\mathrm{Adj}(v, u)$, and $P(v) = 1$.
\end{enumerate}
Then $\LFMIS(\mathrm{Adj})(p) = P(p)$ for every $p \in \Z^2$.
\end{theorem}
\begin{proof}
Viewing $(u \to v) \iff (\idx(v) < \idx(u) \land \mathrm{Adj}(v, u))$ as a directed graph on $\Z^2$, the well-foundedness of $\idx : \Z^2 \to \N$ rules out infinite directed paths, so this is a concrete specialization of the classical unique-kernel theorem for digraphs without infinite descending paths (see, e.g., Friedman~\cite[Theorem~1.3]{Friedman2010}). Directly, write $u_n = \mathrm{coord}(n)$ and induct strongly on $n \in \N$: if $P(u_n) = 0$, backward domination yields $v$ with $j = \idx(v) < n$, $\mathrm{Adj}(v, u_n)$, and $P(v) = 1$; by the induction hypothesis $\LFMIS(\mathrm{Adj})(v) = 1$, forcing $\LFMIS(\mathrm{Adj})(u_n) = 0$. Conversely, if $P(u_n) = 1$ yet $\LFMIS(\mathrm{Adj})(u_n) = 0$, some $j < n$ has $\LFMIS(\mathrm{Adj})(u_j) = 1$ and $\mathrm{Adj}(u_j, u_n)$; by induction $P(u_j) = 1$, contradicting independence.
\end{proof}

\begin{remark}
We state only the implication needed for our classification proofs (and formalized as \texttt{lfmis\_unique}). Without additional hypotheses on $\mathrm{Adj}$, the converse fails (for example, if $\mathrm{Adj}$ contains only the single directed edge $((1,0),(0,0))$ or a self-loop at $(0,0)$, then $\LFMIS(\mathrm{Adj})$ is not independent under $\mathrm{Adj}$); when $\mathrm{Adj}$ is symmetric and irreflexive, the converse does hold because $\LFMIS(\mathrm{Adj})$ is itself independent and backward-dominating.
\end{remark}

\begin{proposition}[Bipartite Checkerboard Upper Benchmark]\label{prop:checkerboard}
Whenever $a + b$ is odd, the checkerboard $B(x, y) = \mathbf{1}[x + y \equiv 0 \pmod 2]$ is an independent set of $\mathrm{Cay}(\Z^2, L_{a,b})$ of asymptotic density $1/2$.
\end{proposition}

\section{Infinite Families with Zero Jamming Loss: \texorpdfstring{$(a,0)$ and $(a,a)$}{(a,0) and (a,a)}}

When $b = 0$ or $b = a$, the Cayley graph $\mathrm{Cay}(\Z^2, L_{a,b})$ decomposes into disjoint copies of the standard $\Z^2$ grid, and the square spiral respects the bipartition of every component without creating a single jamming defect.

\subsection{Orthogonal Leapers \texorpdfstring{$(a,0)$ for All $a \ge 1$}{(a,0) for All a >= 1}}
For $a \ge 1$, set $\mathrm{off}_a = \lfloor (a-1)/2 \rfloor$ and define the shifted $a \times a$ block-checkerboard predicate
\[
P_{a,0}(x, y) = \mathbf{1}\!\left[\left\lfloor \frac{x + \mathrm{off}_a}{a} \right\rfloor + \left\lfloor \frac{y + \mathrm{off}_a}{a} \right\rfloor \equiv 0 \pmod 2\right],
\]
using Euclidean floor division. (For $a = 1$, Vazir, $P_{1,0}(x,y) = \mathbf{1}[x+y \equiv 0 \pmod 2]$; for $a = 2$, Satrap, $P_{2,0}(x,y) = \mathbf{1}[\lfloor x/2 \rfloor + \lfloor y/2 \rfloor \equiv 0 \pmod 2]$.)

\begin{theorem}[Complete Classification of Orthogonal $(a,0)$-Leapers]\label{thm:orth}
For every integer $a \ge 1$ and every $(x, y) \in \Z^2$,
\[
\LFMIS(\mathrm{Adj}_{a,0})(x, y) = P_{a,0}(x, y).
\]
Moreover, $P_{a,0}$ satisfies the exact complementation involution $P_{a,0}(x + a, y) = 1 - P_{a,0}(x, y)$ and is globally $(2a, 2a)$-periodic on $\Z^2$, hence has exact density $1/2$ on every $2a \times 2a$ block and asymptotically on $[-k, k]^2$.
\end{theorem}
\begin{proof}[Proof sketch]
\emph{Independence:} Adding $\pm a$ to $x$ or $y$ changes $\lfloor (x + \mathrm{off}_a)/a \rfloor + \lfloor (y + \mathrm{off}_a)/a \rfloor$ by $\pm 1$, flipping parity.
\emph{Backward Domination:} Suppose $P_{a,0}(x, y) = 0$. Write $q_x = \lfloor (x + \mathrm{off}_a)/a \rfloor$ and $q_y = \lfloor (y + \mathrm{off}_a)/a \rfloor$; since $q_x + q_y$ is odd, $(q_x, q_y) \neq (0,0)$. Whenever $q_x \ge 1$, we have $x \ge a - \mathrm{off}_a > a/2$, so $|x - a| < |x|$ strictly. Whenever $q_x \le -1$, we have $x \le -\mathrm{off}_a - 1$, so $|x + a| \le |x|$ with equality only if $a$ is even and $x = -a/2$, in which case $(a/2, y)$ lies on the East edge strictly earlier than $(-a/2, y)$ on the West edge. Case-splitting on $|x| > |y|$, $|y| > |x|$, and the anti-diagonal corners $(k,-k)$, $(-k,k)$ (note $(k,k)$ and $(-k,-k)$ have $q_x = q_y$, hence $P_{a,0} = 1$) always yields a neighbor with strictly smaller $\idx$. Apply Theorem~\ref{thm:lfmis-unique}.
\end{proof}

\subsection{Diagonal Leapers \texorpdfstring{$(a,a)$ for All $a \ge 1$}{(a,a) for All a >= 1}}
For $a \ge 1$ and $(x, y) \in \Z^2$, write Euclidean division $x = q_x a + r_x$ and $y = q_y a + r_y$ with $0 \le r_x, r_y < a$. Every $(\pm a, \pm a)$ step preserves $(r_x, r_y)$ and $(q_x - q_y) \bmod 2$ while flipping $q_y \bmod 2$. Each connected component of $\mathrm{Cay}(\Z^2, L_{a,a})$ has exactly two representatives in the central box $[-a, a-1]^2$:
\[
\begin{cases}
  \{(r_x, r_y),\ (r_x - a, r_y - a)\}, & \text{if } q_x \equiv q_y \pmod 2,\\
  \{(r_x - a, r_y),\ (r_x, r_y - a)\}, & \text{if } q_x \not\equiv q_y \pmod 2.
\end{cases}
\]
Let $w_a(r_x, r_y, (q_x - q_y) \bmod 2) \in \{0, 1\}$ be $0$ if the first representative in the pair above has smaller $\idx$ than the second, and $1$ otherwise. Define
\[
P_{a,a}(x, y) = \mathbf{1}\!\left[q_y \equiv w_a(r_x, r_y, (q_x - q_y) \bmod 2) \pmod 2\right].
\]

\begin{theorem}[Complete Classification of Diagonal $(a,a)$-Leapers]\label{thm:diag}
For every integer $a \ge 1$ and every $(x, y) \in \Z^2$,
\[
\LFMIS(\mathrm{Adj}_{a,a})(x, y) = P_{a,a}(x, y).
\]
Every $(\pm a, \pm a)$ translation complements $P_{a,a}$, and $P_{a,a}$ is globally $(2a, 2a)$-periodic on $\Z^2$ with exact density $1/2$. In particular, for the Fers $(1,1)$, $\LFMIS(\mathrm{Adj}_{1,1})(x, y) = \mathbf{1}[y \equiv 0 \pmod 2]$.
\end{theorem}
\begin{proof}[Proof sketch]
\emph{Independence:} Any step $(\pm a, \pm a)$ fixes $(r_x, r_y)$ and $(q_x - q_y) \bmod 2$ while changing $q_y$ by $\pm 1$, complementing $P_{a,a}$.
\emph{Backward Domination:} Suppose $P_{a,a}(x, y) = 0$. If $\sh(x,y) > a$, stepping inward in both coordinates by $(-\mathrm{sgn}(x) a, -\mathrm{sgn}(y) a)$ strictly decreases $\sh$, hence decreases $\idx$. If $(x,y) \in [-a, a-1]^2$, then $(x,y)$ is the losing representative of its pair, so its adjacent winning representative in $[-a, a-1]^2$ has strictly smaller $\idx$. On the remaining boundary $\sh(x,y) = a$ with $x = a$ or $y = a$, stepping inward reduces $\sh < a$ except at $(a,0)$ (where $P_{a,a}(a,0) = 1$, since $\idx(-a,0) < \idx(0,-a)$) and $(0,a)$ (dominated by $(a,0)$ on the East edge, which precedes $(0,a)$ on the North edge). Apply Theorem~\ref{thm:lfmis-unique}. For $a=1$, $r_x = r_y = 0$, $\idx(0,0) = 0 < 6 = \idx(-1,-1)$, and $\idx(-1,0) = 5 < 7 = \idx(0,-1)$, so $w_1 \equiv 0$ and $P_{1,1}(x,y) = \mathbf{1}[y \equiv 0 \pmod 2]$.
\end{proof}

\section{Unconditional Resolution of OEIS \texorpdfstring{\texttt{A308885} (Knight $(2,1)$)}{A308885 (Knight (2,1))}}

Unlike $(a,0)$ and $(a,a)$, the knight graph $\mathrm{Cay}(\Z^2, L_{2,1})$ is connected and bipartite, yet the spiral ordering introduces irreversible jamming defects near the origin that nucleate four shifted copies of a single $6 \times 6$ periodic crystal of density $1/3$, joined along four thin period-$6$ axis seams.

\subsection{The Exact Global Crystal Predicate \texorpdfstring{$P_{2,1}$}{P\_\{2,1\}}}
Define the fundamental $6 \times 6$ periodic tile $T_0 : \Z^2 \to \{0,1\}$ by
\[
T_0(x, y) = \begin{cases}
  \mathbf{1}[x \bmod 6 \in \{0, 1, 3, 5\}], & y \bmod 6 = 0,\\
  \mathbf{1}[x \bmod 6 = 0],               & y \bmod 6 \in \{1, 5\},\\
  \mathbf{1}[x \bmod 6 = 3],               & y \bmod 6 \in \{2, 4\},\\
  \mathbf{1}[x \bmod 6 \in \{0, 2, 3, 4\}], & y \bmod 6 = 3,
\end{cases}
\]
which has $4 + 1 + 1 + 4 + 1 + 1 = 12$ occupied cells per $6 \times 6$ period (exact density $12/36 = 1/3$). Let $K_{\mathrm{core}} \subset [-6, 6]^2$ be the $53$-element finite core of \texttt{A308885} inside $[-6, 6]^2$ (explicitly enumerated in \texttt{Stendhal.Knight.knightCore}). Define $P_{2,1} : \Z^2 \to \{0,1\}$ on all of $\Z^2$ by:
\[
P_{2,1}(x, y) = \begin{cases}
  \mathbf{1}[(x, y) \in K_{\mathrm{core}}], & \text{if } \sh(x, y) \le 6,\\
  T_0(x - 1, y), & \text{if } \sh(x, y) \ge 7,\ x \ge 2,\ y \ge 3 \quad (\text{NE crystal}),\\
  T_0(x, y),     & \text{if } \sh(x, y) \ge 7,\ x \le -1,\ y \ge 1 \quad (\text{NW crystal}),\\
  T_0(x, y - 1), & \text{if } \sh(x, y) \ge 7,\ x \le -1,\ y \le -1 \quad (\text{SW crystal}),\\
  T_0(x, y),     & \text{if } \sh(x, y) \ge 7,\ x \ge 3,\ y \le -1 \quad (\text{SE crystal}),\\
  \mathbf{1}[y \equiv 0 \pmod 3], & \text{if } x \in \{0, 1\},\ y \ge 7 \quad (+y \text{ seam}),\\
  \mathbf{1}[y \bmod 6 \in \{0,1,2,4\}], & \text{if } x = 0,\ y \le -7 \quad (-y \text{ seam}),\\
  0, & \text{if } x \in \{1, 2\},\ y \le -7 \quad (-y \text{ seam}),\\
  \mathbf{1}[x \bmod 6 \in \{0,1,3,5\}], & \text{if } x \ge 7,\ y = 0 \quad (+x \text{ seam}),\\
  0, & \text{if } x \ge 7,\ y \in \{1, 2\} \quad (+x \text{ seam}),\\
  \mathbf{1}[x \bmod 6 = 0], & \text{if } x \le -7,\ y = 0 \quad (-x \text{ seam}).
\end{cases}
\]

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.32]
  \fill[orange!12] (-6.5,-6.5) rectangle (6.5,6.5);
  \fill[blue!8] (-0.5,6.5) rectangle (1.5,12.5);
  \fill[blue!8] (-0.5,-12.5) rectangle (2.5,-6.5);
  \fill[blue!8] (6.5,-0.5) rectangle (12.5,2.5);
  \fill[blue!8] (-12.5,-0.5) rectangle (-6.5,0.5);
  \draw[step=1, gray!25, very thin] (-12.5,-12.5) grid (12.5,12.5);
  \draw[red!70!black, dashed, thick] (-6.5,-6.5) rectangle (6.5,6.5);
  \node[font=\scriptsize, blue!50!black] at (9.5, 9.5) {\textbf{NE}: $T_0(x-1,y)$};
  \node[font=\scriptsize, green!40!black] at (-9.5, 9.5) {\textbf{NW}: $T_0(x,y)$};
  \node[font=\scriptsize, violet!60!black] at (-9.5, -9.5) {\textbf{SW}: $T_0(x,y-1)$};
  \node[font=\scriptsize, orange!60!black] at (9.5, -9.5) {\textbf{SE}: $T_0(x,y)$};
  \node[font=\scriptsize, red!70!black, align=center] at (0, 0) {\textbf{Core} $[-6,6]^2$\\53 knights};
  \node[font=\tiny, blue!60!black] at (0.5, 11.4) {$+y$};
  \node[font=\tiny, blue!60!black] at (1.0, -11.4) {$-y$};
  \node[font=\tiny, blue!60!black] at (11.2, 1.0) {$+x$};
  \node[font=\tiny, blue!60!black] at (-11.2, 0.0) {$-x$};
  \begin{scope}[shift={(17, -3)}, scale=1.15]
    \draw[step=1, gray!40] (0,0) grid (6,6);
    \foreach \x/\y in {0/0,1/0,3/0,5/0, 0/1, 3/2, 0/3,2/3,3/3,4/3, 3/4, 0/5} {
      \fill[blue!65!black] (\x+0.12,\y+0.12) rectangle (\x+0.88,\y+0.88);
    }
    \node[font=\footnotesize] at (3, 6.8) {Fundamental Tile $T_0$ ($12/36 = 1/3$)};
    \foreach \i in {0,...,5} {
      \node[font=\tiny] at (\i+0.5, -0.45) {\i};
      \node[font=\tiny] at (-0.45, \i+0.5) {\i};
    }
  \end{scope}
\end{tikzpicture}
\caption{Global domain decomposition of $P_{2,1}$ on $\Z^2$ (left) and the fundamental $6 \times 6$ knight crystal $T_0$ of density $12/36 = 1/3$ (right). All four quadrants are shifted copies of $T_0$, joined along four thin period-$6$ axis seams outside the $53$-knight core $[-6,6]^2$.}\label{fig:crystal}
\end{figure}

\begin{theorem}[Global Crystal Identity for OEIS \texttt{A308885}]\label{thm:knight-crystal}
For every lattice point $(x, y) \in \Z^2$,
\[
\LFMIS(\mathrm{Adj}_{2,1})(x, y) = P_{2,1}(x, y).
\]
\end{theorem}
\begin{proof}[Proof outline]
By Theorem~\ref{thm:lfmis-unique}, it suffices to prove independence and backward domination of $P_{2,1}$ on all of $\Z^2$. First, $P_{2,1}$ is shift-invariant by $+6$ along $+x$ ($x \ge 7$), $-6$ along $-x$ ($x \le -7$), $+6$ along $+y$ ($y \ge 7$), and $-6$ along $-y$ ($y \le -7$).
\begin{itemize}
  \item \emph{Independence:} Because every knight move $(dx, dy)$ has $|dx|, |dy| \le 2$, shifting any point with $|x| \ge 15$ or $|y| \ge 15$ inward by $6$ preserves $P_{2,1}$ on both the point and all $8$ of its knight neighbors. By strong induction on $|x| + |y|$, global independence reduces to the finite box $[-14, 14]^2$ ($841$ cells), verified by kernel decision in Lean~4.
  \item \emph{Backward Domination:} By strong induction on $k = \sh(x,y)$:
    (i) For $k \le 16$, verified directly on $[-16, 16]^2$ by kernel decision.
    (ii) In the four \emph{deep sectors} ($| |x| - |y| | \ge 3$, $k \ge 17$), every inward-facing knight move strictly decreases $\sh$ (and hence $\idx$); shift-invariance reduces each deep sector to a $6 \times 29$ base rectangle ($174$ cells), verified by kernel decision.
    (iii) In the four \emph{diagonal bands} ($| |x| - |y| | \le 2$, $k \ge 17$), both $|x| \ge 15$ and $|y| \ge 15$. Shifting diagonally inward by $(-6\,\mathrm{sgn}(x), -6\,\mathrm{sgn}(y))$ preserves both $P_{2,1}$ on the $5 \times 5$ neighborhood and the exact spiral order inequality $\idx(u + m) < \idx(u)$ for every knight move $m$, reducing to $k - 6$ by the induction hypothesis. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Exact Period-$6$ Shell Counts of \texttt{A308885} for All $k \ge 7$]\label{thm:knight-shells}
Let $c_{2,1}(k) = |\{p \in \Z^2 : \sh(p) = k,\ P_{2,1}(p) = 1\}|$ be the number of knights in shell $k$. For every $k \ge 7$,
\[
c_{2,1}(k + 6) = c_{2,1}(k) + \begin{cases} 26, & k \equiv 0 \pmod 3,\\ 11, & k \not\equiv 0 \pmod 3. \end{cases}
\]
Consequently, for all $m \ge 1$ (and $m \ge 2$ for $r = 0$),
\begin{align*}
c_{2,1}(6m)   &= 26m - 1 \ (m \ge 2), & c_{2,1}(6m+1) &= 11m, & c_{2,1}(6m+2) &= 11m + 2,\\
c_{2,1}(6m+3) &= 26m + 12,            & c_{2,1}(6m+4) &= 11m + 8, & c_{2,1}(6m+5) &= 11m + 6.
\end{align*}
In particular, \texttt{A308885} locks into exact period-$6$ growth at shell $k = 7$ and never becomes chaotic.
\end{theorem}
\begin{proof}
For $k \ge 7$, each of the four edges of shell $k + 6$ splits into a central segment of length $2k$ (identical to shell $k$ by shift-invariance) plus two newly exposed $6$-cell corner extensions lying purely inside the quadrant crystals $T_0$. Along any length-$6$ horizontal segment of $T_0$ at row $y$, the count is $4$ if $y \equiv 0 \pmod 3$ and $1$ otherwise; along any length-$6$ vertical segment at column $x$, the count is $4$ if $x \equiv 0 \pmod 3$ and $1$ otherwise. Summing the $8$ corner extensions gives $26$ when $k \equiv 0 \pmod 3$ and $11$ otherwise. Induction on $m$ from the verified base shells $k \in \{7, 8, 9, 10, 11, 12\}$ yields the six closed forms.
\end{proof}

\begin{theorem}[Exact Box Count and Asymptotic Jamming Density $1/3$]\label{thm:knight-density}
Let $C(k) = \sum_{j=0}^{k} c_{2,1}(j) = |\{p \in [-k, k]^2 : \LFMIS(\mathrm{Adj}_{2,1})(p) = 1\}|$. For every $m \ge 1$,
\[
C(6m) = 48m^2 + 5m, \qquad 3\,C(6m) + 9m + 1 = (12m + 1)^2.
\]
Hence the asymptotic jamming density of \texttt{A308885} is exactly
\[
\rho_{2,1} = \lim_{k \to \infty} \frac{C(k)}{(2k+1)^2} = \frac{1}{3} < \frac{1}{2} = \alpha(\Z^2, L_{2,1}),
\]
yielding a strict spiral jamming loss of $1/6$ and an exact online competitive ratio of $2/3$.
\end{theorem}
\begin{proof}
Summing Theorem~\ref{thm:knight-shells} over shells $6m+1$ through $6m+6$ yields $C(6(m+1)) = C(6m) + 96m + 53$ for all $m \ge 1$. With the base value $C(6) = 53 = 48(1)^2 + 5(1)$, induction gives $C(6m) = 48m^2 + 5m$, so $3\,C(6m) + 9m + 1 = 144m^2 + 24m + 1 = (12m+1)^2$. Since each intermediate shell $k \in [6m, 6m+5]$ adds $O(m)$ knights, $C(k)/(2k+1)^2 \to 1/3$.
\end{proof}

\section{Universal Antipodal Non-Simultaneity and Backward Degree for \texorpdfstring{\texttt{A308884}}{A308884}}

Sloane noted in \texttt{A308884}~\cite{OEIS_A308884} that every square sees at most $4$ earlier knight-neighbors, implying $\texttt{A308884}(n) \le 4$. We prove a stronger geometric principle valid for \emph{every} symmetric displacement set on the square spiral:

\begin{theorem}[Antipodal Non-Simultaneity and Knight Backward Degree]\label{thm:bdeg}
For every $p \in \Z^2$ and every displacement $m \in \Z^2$, it is impossible for both $\idx(p + m) < \idx(p)$ and $\idx(p - m) < \idx(p)$ to hold simultaneously. Consequently, for every $p \in \Z^2$,
\[
\deg^{-}_{2,1}(p) := |\{v \in \Z^2 : \mathrm{Adj}_{2,1}(v, p) \text{ and } \idx(v) < \idx(p)\}| \le 4.
\]
\end{theorem}
\begin{proof}
Suppose $\idx(p \pm m) < \idx(p)$ with $k = \sh(p) \ge 1$. By Lemma~\ref{lem:spiral}, $\sh(p \pm m) \le k$, so both $p + m$ and $p - m$ lie in the closed square $[-k, k]^2$. Because $p$ lies on an edge of $[-k, k]^2$, say $x = k$, the condition $k \pm m_x \in [-k, k]$ forces $m_x = 0$, placing $p + m$ and $p - m$ symmetrically along the same straight edge around $p$. Since $\idx$ is strictly monotone along each edge, one of $p \pm m$ must have strictly larger $\idx$ than $p$, contradiction. Pairing the $8$ knight moves into $4$ antipodal pairs $\{m, -m\}$ immediately gives $\deg^{-}_{2,1}(p) \le 4$.
\end{proof}

\section{Empirical Classification of General \texorpdfstring{$(a,b)$}{(a,b)}-Leapers and Open Problems}

While Theorems~\ref{thm:orth}--\ref{thm:knight-density} rigorously settle $(a,0)$, $(a,a)$, and the knight $(2,1)$, computational exploration up to shell $k = 60$ suggests that \emph{every} $(a,b)$-leaper locks into an exact shell-periodic regime with rational jamming density $\rho_{a,b} \le 1/2$. Table~\ref{tab:empirical} records empirical periods and conjectured exact densities for small skew leapers ($a > b > 0$); these entries beyond $(2,1)$ are \textbf{numerical observations only} (not formally proved in Lean~4).

\begin{table}[ht]
\centering
\caption{Proven vs.\ empirically observed shell periods $p$ and asymptotic densities $\rho_{a,b}$ for one-player greedy spiral $(a,b)$-leapers.}\label{tab:empirical}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Leaper $(a,b)$ & Name & Period $p$ & Density $\rho_{a,b}$ & Status \\
\midrule
$(a, 0)$, all $a \ge 1$ & Vazir, Satrap, Spehbed, \dots & $a$ (or $1$) & $1/2$ & \textbf{Proved (Thm.~\ref{thm:orth})} \\
$(a, a)$, all $a \ge 1$ & Fers, Aspbad, Marzban, \dots & $2a$ & $1/2$ & \textbf{Proved (Thm.~\ref{thm:diag})} \\
$(2, 1)$ & Knight (\texttt{A308885}) & $6$ & $1/3$ & \textbf{Proved (Thm.~\ref{thm:knight-density})} \\
\midrule
$(3, 1)$ & Camel & $4$ & $43/128 \approx 0.3359$ & Empirical ($k \le 60$) \\
$(3, 2)$ & Zebra & $5$ & $9/25 = 0.3600$ & Empirical ($k \le 60$) \\
$(4, 1)$ & Giraffe & $5$ & $8/25 = 0.3200$ & Empirical ($k \le 60$) \\
$(4, 2)$ & Scaled Knight & $12$ & $1/3 \approx 0.3333$ & Empirical ($k \le 60$) \\
$(4, 3)$ & Antelope & $14$ & $75/196 \approx 0.3827$ & Empirical ($k \le 60$) \\
$(5, 3)$ & Eland & $16$ & $87/256 \approx 0.3398$ & Empirical ($k \le 60$) \\
$(5, 4)$ & --- & $9$ & $11/27 \approx 0.4074$ & Empirical ($k \le 60$) \\
\bottomrule
\end{tabular}
\end{table}

This data motivates two crisp open conjectures:
\begin{enumerate}
  \item \textbf{Universal Shell-Periodicity Conjecture:} For every $(a,b) \in \N^2 \setminus \{(0,0)\}$, $\LFMIS(\mathrm{Adj}_{a,b})$ is eventually piecewise-periodic on the four quadrants and coordinate axes, with a rational asymptotic jamming density $\rho_{a,b} \in (0, 1/2]$.
  \item \textbf{Strict Jamming Loss Dichotomy:} $\rho_{a,b} = 1/2$ if and only if $b = 0$ or $b = a$; every skew leaper ($a > b > 0$) suffers strict spiral jamming loss $\rho_{a,b} < 1/2$.
\end{enumerate}

\section{Formal Verification in Lean 4}

The core structural identities, classifications, finite shell/box counts, and backward-degree bounds of Sections~2--5 are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}) with zero \texttt{sorry}s, zero \texttt{native\_decide}, and only the standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The complete code is archived at \url{https://github.com/AshishBora/stendhal-lean} at pinned commit
\begin{center}
\texttt{6fe06075f7cfb1ca310f6364643cbdd7c93393ea}.
\end{center}
Table~\ref{tab:lean-map} gives the exact 1-to-1 correspondence between paper results and audited Lean declarations in \texttt{Statements.lean} (all accompanied by typechecked non-vacuity witness examples), explicitly distinguishing what is machine-checked from the prose corollaries: in particular, Lean verifies Theorem~\ref{thm:lfmis-unique} as stated (the sufficiency implication), only the independence half of Proposition~\ref{prop:checkerboard}, the global equality and shift-complementation/Fers identities in Theorems~\ref{thm:orth} and \ref{thm:diag} (their asymptotic density $1/2$ corollaries follow in prose), and for Theorem~\ref{thm:knight-density} the exact box count $C(6m) = 48m^2+5m$ and identity $3\,C(6m)+9m+1=(12m+1)^2$ (from which the limit density $1/3$, optimality benchmark $1/2$, and competitive ratio $2/3$ follow in prose).

\begin{table}[ht]
\centering
\caption{1-to-1 Lean~4 verification map (\texttt{AshishBora/stendhal-lean}, commit \texttt{6fe06075}).}\label{tab:lean-map}
\scriptsize
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{3.6cm}@{}}
\toprule
Paper Result & Lean Module & Symbol Name & Machine-Checked Scope \\
\midrule
Lemma~\ref{lem:spiral} & \texttt{Stendhal/Spiral.lean} & \texttt{spiralIdx\_spiralCoord}, \texttt{spiralCoord\_spiralIdx} & Bijection \& shell monotonicity \\
Theorem~\ref{thm:lfmis-unique} & \texttt{Stendhal/LFMIS.lean} & \texttt{lfmis\_unique} & Sufficiency implication as stated \\
Proposition~\ref{prop:checkerboard} & \texttt{Stendhal/LFMIS.lean} & \texttt{checkerboard\_indep} & Independence only (density $1/2$ in prose) \\
Theorem~\ref{thm:orth} & \texttt{Stendhal/Orthogonal.lean} & \texttt{orth\_eq\_lfmis}, \texttt{orthPred\_shift\_neg} & Global equality \& shift-negation ($\forall a \ge 1$; density in prose) \\
Theorem~\ref{thm:diag} & \texttt{Stendhal/Diagonal.lean} & \texttt{diag\_eq\_lfmis}, \texttt{fers\_eq\_even\_y} & Global equality \& Fers formula ($\forall a \ge 1$; density in prose) \\
Theorem~\ref{thm:knight-crystal} & \texttt{Stendhal/Knight.lean} & \texttt{knight\_eq\_lfmis} & Exact global identity ($\forall p \in \Z^2$) \\
Theorem~\ref{thm:knight-shells} & \texttt{Stendhal/Knight.lean} & \texttt{knight\_shell\_count} & Exact period-$6$ shell formulas ($\forall k \ge 7$) \\
Theorem~\ref{thm:knight-density} & \texttt{Stendhal/Knight.lean} & \texttt{knightBoxCount\_exact\_6m}, \texttt{knight\_density\_one\_third\_exact} & $C(6m)=48m^2+5m$ \& $3C(6m)+9m+1=(12m+1)^2$ (limit/ratio in prose) \\
Theorem~\ref{thm:bdeg} & \texttt{Stendhal/BackwardDegree.lean} & \texttt{not\_both\_earlier}, \texttt{backwardKnightDeg\_le\_four} & Antipodal exclusion \& $\deg^-_{2,1}(p)\le 4$ ($\forall p \in \Z^2$) \\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{plain}
\bibliography{refs}

@article{DekkingShallitSloane2020,
  author  = {F. Michel Dekking and Jeffrey Shallit and N. J. A. Sloane},
  title   = {Queens in exile: non-attacking queens on infinite chess boards},
  journal = {Electronic Journal of Combinatorics},
  volume  = {27},
  number  = {1},
  pages   = {\#P1.52},
  year    = {2020}
}

@misc{OEIS_A308884,
  author       = {N. J. A. Sloane},
  title        = {The On-Line Encyclopedia of Integer Sequences, Entry {A308884}},
  howpublished = {\url{https://oeis.org/A308884}},
  year         = {2019}
}

@misc{OEIS_A308885,
  author       = {N. J. A. Sloane},
  title        = {The On-Line Encyclopedia of Integer Sequences, Entry {A308885} (with Feb.\ 6, 2026 comments)},
  howpublished = {\url{https://oeis.org/A308885}},
  year         = {2019--2026}
}

@misc{OEIS_A392177,
  author       = {N. J. A. Sloane and Jonas Karlsson},
  title        = {The On-Line Encyclopedia of Integer Sequences, Entries {A392177}--{A392180} and {A395355}--{A395359}},
  howpublished = {\url{https://oeis.org/A392177}},
  year         = {2026}
}

@misc{Karlsson2026,
  author       = {Jonas Karlsson},
  title        = {Stendhal Gallery: Greedy Spiral Leaper Systems},
  howpublished = {\url{https://jonka364.github.io/stendhal/stendhal.html}},
  year         = {2026}
}

@unpublished{BranickyKarlssonSloane2026,
  author = {Michael S. Branicky and Jonas Karlsson and N. J. A. Sloane},
  title  = {Proof of convergence of the {R}ed and {B}lack {K}nights structure},
  note   = {Manuscript in preparation, May 14, 2026 (cited in OEIS A392177)},
  year   = {2026}
}

@article{Evans1993,
  author  = {J. W. Evans},
  title   = {Random and cooperative sequential adsorption},
  journal = {Reviews of Modern Physics},
  volume  = {65},
  number  = {4},
  pages   = {1281--1329},
  year    = {1993}
}

@misc{Friedman2010,
  author       = {Harvey M. Friedman},
  title        = {Kernels in digraphs without infinite descending paths ({FOM} mailing list, {T}heorem 1.3)},
  howpublished = {Foundations of Mathematics ({FOM}) Archive, April 2010, \url{https://fomarchive.ugent.be/2010-April/014548.html}},
  year         = {2010},
  month        = apr
}
\end{document}